\documentclass[reqno,oneside,12pt]{amsproc}
\usepackage[unicode]{hyperref} 
\usepackage{fancybox,comment,xcolor}
\usepackage{amssymb}
\usepackage{amsfonts,mathrsfs}
\usepackage{amsmath}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{enumerate}
\usepackage{mleftright}
\DeclareMathAlphabet{\mathpzc}{OT1}{pzc}{m}{it}
\mleftright
\usepackage[all]{xy}
\calclayout
\mathtoolsset{showonlyrefs=true}
\numberwithin{equation}{section}
\makeatletter
\newcommand{\shortmathcal}[1]{\@tfor\ch:=#1\do{
\expandafter\edef\csname c\ch\endcsname{\noexpand\mathcal{\ch}}
}}
\newcommand{\shortmathbb}[1]{\@tfor\ch:=#1\do{
\expandafter\edef\csname bb\ch\endcsname{\noexpand\mathbb{\ch}}
}}
\newcommand{\shortmathbf}[1]{\@tfor\ch:=#1\do{
\expandafter\edef\csname b\ch\endcsname{\noexpand\mathbf{\ch}}
}}
\newcommand{\shortboldsymbol}[1]{\@tfor\ch:=#1\do{
\expandafter\edef\csname bs\ch\endcsname{\noexpand\boldsymbol{\ch}}
}}
\newcommand{\shortmathfrak}[1]{\@tfor\ch:=#1\do{
\expandafter\edef\csname f\ch\endcsname{\noexpand\mathfrak{\ch}}}}
\newcommand{\shortmathscr}[1]{\@tfor\ch:=#1\do{
\expandafter\edef\csname s\ch\endcsname{\noexpand\mathscr{\ch}}}}
\newcommand{\shortmathrm}[1]{\@tfor\ch:=#1\do{
\expandafter\edef\csname r\ch\endcsname{\noexpand\mathrm{\ch}}
}}
\makeatother
\shortmathcal{ABCDEFGHIJKLMNOPQRSTUVWXYZ}
\shortmathbb{ABCDEFGHIJKLMNOPQRSTUVWXYZ}
\shortmathbf{ABCDEFGHIJKLMNOPQRSTUVWXYZabcdefghijklmnopqrstuvwxyz}
\shortboldsymbol{ABCDEFGHIJKLMNOPQRSTUVWXYZabcdefghijklmnopqrstuvwxyz}
\shortmathfrak{ABCDEFGHIJKLMNOPQRSTUVWXYZabcdefghjklmnopqrstuvwxyz}
\shortmathscr{ABCDEFGHIJKLMNOPQRSTUVWXYZ}
\shortmathrm{ABCDEFGHIJKLMNOPQRSTUVWXYZabcdfghijklmnopqrstuvwxyz}
\DeclareFontEncoding{OT2}{}{}
\DeclareFontSubstitution{OT2}{cmr}{m}{n}
\DeclareFontFamily{OT2}{cmr}{\hyphenchar\font45 }
\DeclareFontShape{OT2}{cmr}{m}{n}{
<5><6><7><8><9>gen*wncyr
<10><10.95><12><14.4><17.28><20.74><24.88>wncyr10}{}
\DeclareFontShape{OT2}{cmr}{b}{n}{
<5><6><7><8><9>gen*wncyb
<10><10.95><12><14.4><17.28><20.74><24.88>wncyb10}{}
\DeclareMathAlphabet{\mathcyr}{OT2}{cmr}{m}{n}
\DeclareMathAlphabet{\mathcyb}{OT2}{cmr}{b}{n}
\SetMathAlphabet{\mathcyr}{bold}{OT2}{cmr}{b}{n}

\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\id}{\mathrm{id}}

\newcommand{\Vect}{\mathsf{Vect}}

\newcommand{\re}{\mathrm{E}}

\newcommand{\pr}{\mathrm{pr}}

\newcommand{\Spec}{\mathrm{Spec}}

\newcommand{\hotimes}{\mathbin{\widehat{\otimes}}}

\newcommand{\jump}[1]{\ensuremath{[\![#1]\!]}}

\DeclareMathOperator{\Span}{span}

\newcommand{\sh}{\mathbin{\mathcyr{sh}}}

\newcommand{\GRT}{\mathsf{GRT}}
\newcommand{\DMR}{\mathsf{DMR}}
\newcommand{\KRV}{\mathsf{KRV}}

\newcommand{\KZ}{\mathrm{KZ}}
\newcommand{\hyp}{\mathchar`-}

\newcommand{\hcV}{\widehat{\cV}}

\newcommand{\rev}{\mathrm{rev}}
\newcommand{\inert}{\mathrm{inert}}

\newcommand{\hff}{\hat{\ff}}
\newcommand{\hcM}{\widehat{\cM}}
\newcommand{\hcW}{\widehat{\cW}}

\newcommand{\WDMR}{\mathsf{WDMR}}

\newcommand{\bch}{\mathrm{bch}}

\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\DR}{\mathrm{DR}}
\newcommand{\Kaw}{\mathsf{Kaw}}
\newcommand{\Quad}{\mathrm{quad}}

\newcommand{\col}{\mathrm{col}}
\newcommand{\row}{\mathrm{row}}
\newcommand{\har}{\mathrm{har}}
\newcommand{\shift}{\mathrm{shift}}
\newcommand{\ab}{\mathrm{ab}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks[0]
\title[Double shuffle and Kawashima relations]{Double shuffle and Kawashima relations}
\author{Hanamichi Kawamura, Takumi Maesaka}
\address[Hanamichi Kawamura]{Department of Mathematics, Faculty of Science Division I, Tokyo University of Science, 1-3 Kagurazaka, Shinjuku-ku, Tokyo, 162-8601, Japan}
\email{1125512@ed.tus.ac.jp}
\address[Takumi Maesaka]{Department of Mathematics, Kyushu University, Motooka 744, Nishi-ku, Fukuoka, 819-0395, Japan}
\email{nozaki.takumi.912@s.kyushu-u.ac.jp}
\subjclass[2020]{11M32.}
\keywords{Multiple zeta values, Double shuffle relations, Kawashima relations}
\begin{document}
\begin{abstract}
    We show that Kawashima relations and regularized double shuffle relations are non-canonically equivalent. 
\end{abstract}
\maketitle
\setcounter{tocdepth}{2}
\tableofcontents
\setcounter{section}{-1}
\section{Introduction}\label{sec:introduction}
\emph{Multiple zeta values} (MZVs), defined as
\[ \zeta(k_{1},\ldots,k_{r}) \coloneqq \sum_{0<n_{1}<\cdots<n_{r}}\frac{1}{n_{1}^{k_{1}}\cdots n_{r}^{k_{r}}},\]
define the $\bbQ$-linear map
\begin{align}
    Z\colon\fH^{0}\coloneqq\bbQ\oplus e^1\bbQ\langle e^0,e^1\rangle e^0 &\to \bbR;\\ e^1(e^0)^{k_{1}-1}\cdots e^1(e^0)^{k_{r}-1}&\mapsto\zeta(k_{1},\ldots,k_{r}).
\end{align}
The image is usually denoted by
\[ \cZ \coloneqq \Span_{\bbQ}\{\zeta(k_{1},\ldots,k_{r})\mid r\ge 1,~k_{1},\ldots,k_{r-1}\ge 1,~k_{r}\ge 2\}.\]
Here we understand as $\zeta()=Z(1)=1$. It is well-known to be a commutative $\bbQ$-algebra via the so-called \emph{shuffle relations}.
Determining all algebraic relations among MZVs is equivalent to understanding the structure of the algebra $\cZ$.
Especially, if one obtains an exhaustive family of the relations, then $\fH^0/(\text{such family})$ should be isomorphic to $\cZ$, and thus $\Spec(\fH^{0}/(\text{such family}))=\Spec(\cZ)$. 
The following is a sequence involving candidates already conjectured to be appropriate ones:
\begin{equation}\label{eq:four_groups}
\GRT_{1} \subseteq \DMR_{0} \subseteq \KRV_{2},
\end{equation}
If they all are shown to correspond to the exhaustive family, we would conclude that two $\subseteq$ become $=$.
Since OpenAI \cite{openai_trans} recently showed the transcendence of non-trivial MZVs, we can conclude that $\Spec(\cZ/\pi^{2}\cZ)=\Gal^{\cM,\DR}(\bbZ)_{1}$, namely the \emph{motivic relations} exhaust all relations among MZVs. Moreover, another result of OpenAI \cite{openai_motivic} guarantees that $\Gal^{\cM,\DR}(\bbZ)_{1}=\GRT_{1}$, namely the \emph{associator relations} are equivalent to the motivic relations, and hence $\GRT_{1}$ is shown to correspond to the exhaustive family.\\

The rest two, corresponding to $\DMR_{0}$ and $\KRV_{2}$, are called the \emph{regularized double shuffle relations} and \emph{Kashiwara--Vergne relations}, respectively. The former one is naturally obtained from comparison of the definition of MZVs and the so-called \emph{iterated integral} expression, while the latter one originates from the Lie theory. Alekseev--Torossian's conjecture \cite[Remark 4.11]{at12}, stating $\GRT_{1}\stackrel{?}{=}\KRV_{2}$, is the reason why $\KRV_{2}$ is conjectured to correspond to an exhaustive family of relations among MZVs.\\

The regularized double shuffle relations, although not in the language of schemes but of purely MZVs, conjectured to be another one: the so-called \emph{Kawashima relations} obtained in \cite{kawashima}. Adding it and related ones to the sequence \ref{eq:four_groups}, we obtain:
\[\xymatrix{
    {} & \DMR_{0} \ar[rd] \ar[r] & \KRV_{2}^{\Theta} \ar[d] \\
    \GRT_{1} \ar[r] \ar[ru] & \DMR_{0}^{\Delta} \ar[r] \ar[d] \ar[u] & \KRV_{2} \\
    {} & \Kaw_{0} & {}
}\]
Here $\Kaw_{0}$ is defined to be the set of linear maps on $\fH^{0}$ satisfying the shuffle relations and Kawashima relations. We note that all arrows above can be regarded canonically as an inclusion, and they all would be equality conjecturally.
Here $\Theta$ and $\Delta$ are certain involutions acting on $\KRV_{2}$. They generate the symmetric group $S_{3}$, and the restricted action on $\GRT_{1}$ is known to be identical. Now we can take the other generator of this $S_{3}$ to be \[\rT\coloneqq\Theta\circ\Delta\circ\Theta = \Delta\circ\Theta\circ\Delta,\]
and our main result in this paper is written in terms of it:
\begin{theorem}
    The map $\rT$ gives an isomorphism $\DMR_{0} \to \Kaw_{0}$.
\end{theorem} 
This paper organizes as follows: Sections \ref{sec:1} and \ref{sec:2} are devoted to the preparation. The proof that $\rT$ sends $\DMR_{\mu}$ to $\Kaw_{\mu}$ is desribed in Section \ref{sec:3}, while the converse is shown in Secion \ref{sec:4}.

\section{Preliminaries}\label{sec:1}
\subsection{Shuffle settings}
Hereafter we fix a commutative $\bbQ$-algebra $\bk$.
We denote by $\ff$ the free Lie $\bk$-algebra generated by the formal symbol $e_{0}$ and $e_{1}$. The notation $e_{\infty}\coloneqq -e_{0}-e_{1}$ is also used. It is equipped with the graded structure by the total degree of $e_0$ and $e_1$. The completion of $\ff$ is denoted by $\hff$. The universal enveloping algebra $\cV$ of $\ff$ is canonically isomorphic to the non-commutative polynomial algebra $\cV=\bk\langle e_{0},e_{1}\rangle$. Its completion along the degree is denoted by $\hcV$. For $\varphi\in\hcV$, we denote by $\langle\varphi\mid w\rangle$ the coefficient of $\varphi$ at the word $w$ of $e_{0}$ and $e_{1}$. For an arbitrary topological algebra $A$ and a continuous algebra homomorphism $f\colon \hcV\to A$, we denote $\varphi(f(e_{0}),f(e_{1}))\coloneqq f(\varphi)$ for each $\varphi\in\hcV$. \\

It is well-known that $\hcV$ admits the canonical completed Hopf algebra structure, and its coproduct is given by
\[\Delta^{\cV}(e_{i}) = e_{i}\otimes 1+1\otimes e_{i}.\]
The antipode is defined to be
\[S^{\cV}(\varphi) \coloneqq \rev^{\cV}(\varphi(-e_{0},-e_{1})),\]
where $\rev^{\cV}$ is the algebra anti-automomorphism fixing each $e_{i}$.
The completed Lie algebra $\hff$ is naturally identified with the primitive part of $\hcV$;
\[ \hff = \{\varphi\in\hcV\mid \Delta^{\cV}(\varphi) = \varphi\otimes 1+1\otimes\varphi\}.\]
Similarly, the corresponding group $\Pi\coloneqq\exp(\hff)$ is identified with the group-like part;
\[ \Pi = \{\varphi\in\hcV\mid \Delta^{\cV}(\varphi) = \varphi\otimes\varphi\text{ and }\langle\varphi\mid 1\rangle=1\}.\]
For later use, we define the Lie subalgebra $\fG$ of $\hff$ to be the topological commutator $[\hff,\hff]$. It is also characterized to be the subspace of $\hff$ whose elements do not have terms of degree $1$. Its corresponding group $\cG\coloneqq\exp(\fG)$ is the derived subgroup of $\Pi$.

\subsection{Racinet action and torsors}
For $\varphi\in\Pi$ and $\psi\in\hcV$, we define the \emph{Racinet action} by
\[ \varphi\circledast \psi \coloneqq\psi(\varphi e_{0}\varphi^{-1},e_{1})\varphi. \]
\begin{lemma}[\cite{racinet}]
    The pair $(\Pi,\circledast)$ forms a group.
\end{lemma}
Recall that a \emph{torsor} is a pair $(G,X)$, consisting of a group $G$ and a set $X$ on which $G$ acts freely and transitively. A canonical construction is the \emph{trivial torsor} $(G,G)$ which arises from each group $G$. The action in this case is the left multiplication inside of $G$. 

\subsection{Harmonic settings}
We consider the subalgebra
\[\hcW \coloneqq \bk\oplus \hcV e_{1} \subset \hcV.\]
The family $\{y_{k}\}_{k\ge 1}$ defined by $y_{k}\coloneqq -e_{0}^{k-1}e_{1}$ generates the free subalgebra $\cW\coloneqq\bk\langle y_{1},y_{2},\ldots\rangle$, and the $\hcW$ is the completion along the degree $\deg(y_{k})=k$. We define the algebra homomorphism $\Delta^{\cW}\colon\hcW\to\hcW\hotimes\hcW$ by
\[ \Delta^{\cW}(y_{k}) \coloneqq y_{k}\otimes 1+1\otimes y_{k} + \sum_{\substack{i,j\ge 1\\ i+j=k}}y_{i}\otimes y_{j},\]
and the algebra anti-homomorphism $S^{\cW}\colon\hcW\to\hcW$ by
\[ S^{\cW}\colon \varphi \mapsto \rev^{\cW}(\varphi(-e_{\infty},-e_{1})), \]
where $\rev^{\cW}$ is the algebra anti-automorphism of $\hcW$ fixing each $y_{k}$.

\begin{lemma}[{cf.~\cite{hoffman}}]
    The completed $\bk$-algebra $\hcW$ becomes a completed Hopf $\bk$-algebra with the coproduct $\Delta^{\cW}$ and the antipode $S^{\cW}$.
\end{lemma}
We note that $\hcW$ is not a Hopf subalgebra of $\hcV$, namely $\Delta^{\cV}|_{\hcW}\neq\Delta^{\cW}$.\\

We can rephrase the condition that some element $\varphi\in\hcW$ is group-like; define three algebras as
\begin{align}
    \fH &\coloneqq \bbQ\langle e^0,e^1\rangle, \\
    \fH^1 &\coloneqq \bbQ\oplus e^1\fH,
\end{align}
and $\fH^0 \coloneqq \bbQ\oplus e^1\fH e^0$. The dual $\Hom_{\Vect_{\bbQ}}(\fH,\bk)$ is naturally identified with $\hcV$.
Obviously $\fH^1$ is freely generated by the elements $y^{k}\coloneqq -e^1(e^0)^{k-1}$ as a $\bbQ$-algebra. One equips $\fH^1$ with the so-called \emph{harmonic product}: it is the $\bbQ$-bilinear product $\ast$ on $\fH^1$ defined by the initial condition
\[ w\ast 1=1\ast w=w\quad (w\in\fH^1)\]
and the recursive rule
\[ wy^k \ast w'y^l = (w\ast w'y^l)y^k + (wy^k \ast w')y^l + (w\ast w')y^{k+l}, \]
which is available for $w,w'\in\fH^1$ and $k,l\in\bbZ_{\ge 1}$. It is known to define a commutative $\bbQ$-algebra structure on $\fH^1$ and be the dual of the coproduct $\Delta^{\cW}$ as below.
\begin{lemma}\label{lem:harmonic_dual}
    For $\varphi\in\hcW$ with $\langle\varphi\mid1\rangle=1$, the following are equivalent:
    \begin{enumerate}
        \item $\Delta^{\cW}(\varphi) = \varphi\otimes\varphi$,
        \item The linear map $\fH^1 \to \bk$, determined by $y^{k_1}\cdots y^{k_r}\mapsto \langle \varphi \mid y_{k_{r}}\cdots y_{k_{1}}\rangle$, is a homomorphism on the algebra $(\fH^1,\ast)$.
    \end{enumerate}
\end{lemma}

\subsection{Decompositions via heads and tails}
Though $\hcW$ should be interpreted as a subalgebra of $\hcV$, the canonical projection $\hcV\twoheadrightarrow\hcW$ is determined to be what deletes all terms ending with $e_0$. In the language of \cite{ef1}, it is the composition of the canonical projection $\hcV\twoheadrightarrow\hcM\coloneqq\hcV/\hcV e_{0}$ and the isomorphism $\hcW\simeq\hcM$ as topological $\hcW$-modules. To write it explicitly, we introduce a decomposition notation:
\begin{align}
    \varphi &= \langle \varphi\mid 1\rangle + \varphi_{0}e_0 + \varphi_1e_1 \\ &= \langle\varphi\mid 1\rangle + e_0\varphi^0 + e_1\varphi^1,
\end{align}
for each $\varphi\in\hcV$.

\subsection{Shift operator}
For later use, we also define another decomposition: for $\varphi\in\hcV$, we define a family $\{\varphi_{[0;m]}\}_{m\ge 0}$ of elements in $\hcW$ by the equality
\[\varphi = \sum_{m=0}^{\infty}\varphi_{[0;m]}e_0^m.\]
By definition, we see that $\varphi_{[0;0]}=\langle\varphi \mid 1\rangle +\varphi_1e_1$ is the image of $\varphi\in\hcV$ under the projection $\hcV\twoheadrightarrow\hcW$.\\

Using the above decomposition, we define the linear map $\shift_t\colon\hcV\to\hcW\jump{t}$ by
\[ \shift_t(\varphi) \coloneqq \sum_{m=0}^{\infty}\varphi_{[0;m]}t^{m}.\]
Note that this map is a homomorphism of left $\hcW$-modules. Moreover, considering the $\bk\jump{t}$-module structure
\[t\cdot w\coloneqq we_0\]
on $\hcV$, the map $\shift_t$ gives an isomorphism $\hcV\simeq\hcW\jump{t}$. 

\begin{lemma}\label{lem:derivation}
    Let us denote by $\partial_0$ the continuous derivation on $\hcV$ determined by $e_{0}\mapsto 1$ and $e_1\mapsto 0$. Then we have
    \[ \shift_t(\varphi) = \exp(-t\partial_0)(\varphi_{[0;0]}) \] 
    for all $\varphi\in\cG$.
\end{lemma}
\begin{proof}
    The derivation $\partial_0$ kills every Lie monomial of degree at least two,
    since replacing a letter by $1$ makes the bracket containing it vanish.
    Thus $\partial_0(\log\varphi)=0$ and hence $\partial_0\varphi=0$.
    Since $\partial_0$ preserves $\hcW$, comparison of the coefficients of
    $e_0^m$ in the tail decomposition gives
    \[
       \partial_0(\varphi_{[0;m]})+(m+1)\varphi_{[0;m+1]}=0 .
    \]
    It follows that $\varphi_{[0;m]}=(-\partial_0)^m(\varphi_{[0;0]})/m!$.
    Summing over $m$ proves the assertion.
\end{proof}

\subsection{Double shuffle structure}
For each $\mu\in\bk$, we define
\[ \cG_{\Quad}^{\mu}\coloneqq \{\varphi\in\cG \mid \langle\varphi\mid e_{0}e_{1}\rangle=\mu^{2}/24\}.\]
\begin{lemma}
    \begin{enumerate}
        \item $(\cG_{\Quad}^{0},\circledast)$ forms a group.
        \item For each $\mu\in\bk$, the pair $(\cG_{\Quad}^{0},\cG_{\Quad}^{\mu})$ forms a subtorsor of the trivial torsor attached to $(\Pi,\circledast)$.
    \end{enumerate}
\end{lemma}
\begin{proof}
    Easy.
\end{proof}
We define the gamma function associated to each $\varphi\in\cG$ to be
\[\Gamma_{\varphi}(t) \coloneqq \exp\left(\sum_{k=2}^{\infty}\frac{(-1)^{k+1}}{k}\langle\varphi\mid e_0^{k-1}e_1\rangle t^k\right)\in\bk\jump{t},\]
and it is used to define the following:
\[\varphi^{\ast} \coloneqq \Gamma_{\varphi}(-e_1)^{-1}(1+\varphi_1e_1).\]
For $\varphi\in\cG$, we write $Z_{\varphi}^{\ast}$ for the linear map in
Lemma \ref{lem:harmonic_dual} (2) attached to $\varphi^\ast$. Thus one has
\[
 Z_\varphi^\ast(y^{k_1}\cdots y^{k_r})
 =\langle\varphi^\ast\mid y_{k_r}\cdots y_{k_1}\rangle ,
\]
for each $k_1,\ldots,k_r\ge 1$.
\begin{definition}
    Let $\mu\in\bk$. We define the \emph{double shuffle set} to be
    \[\DMR_{\mu} \coloneqq \{\varphi\in\cG_{\Quad}^{\mu}\mid \Delta^{\cW}(\varphi^{\ast})=\varphi^{\ast}\otimes\varphi^{\ast}\}.\]
\end{definition}
\begin{lemma}[\cite{racinet}]
    \begin{enumerate}
        \item $\DMR_{0}$ is a subgroup of $(\Pi,\circledast)$.
        \item The pair $(\DMR_{0},\DMR_{\mu})$ is a subtorsor of $(\cG^{0}_{\Quad},\cG^{\mu}_{\Quad})$.
    \end{enumerate}    
\end{lemma}
We also introduce the weak version of the double shuffle structure. 
\begin{definition}
    Let $\mu\in\bk$. We denote by $\WDMR_{\mu}$ the set consisting of every $\varphi\in\cG_{\Quad}^{\mu}$ satisfying
    \begin{equation}\label{eq:weak_harmonic}
        Z^{\ast}_{\varphi}(y^k\ast w)=Z^{\ast}_{\varphi}(y^{k})Z^{\ast}_{\varphi}(w)
    \end{equation}
    for all $k\ge 1$ and $w\in\fH^1$.
\end{definition}
The implication $\DMR_{\mu}\subseteq \WDMR_{\mu}$ is obvious, as yielded by Lemma \ref{lem:harmonic_dual}. Note that the authors \cite{km26} conjectured that they would be actually isomorphic.
\begin{lemma}\label{lem:E_s}
    Let $\mu\in\bk$ and $\varphi\in\cG^{\mu}_{\Quad}$. Then the following are equivalent.
    \begin{enumerate}
        \item For all $k\ge 1$, the equality \eqref{eq:weak_harmonic} holds.
        \item For all $k\ge 1$, the equality \[Z^{\ast}_{\varphi}((y^1)^k\ast w)=Z^{\ast}_{\varphi}((y^1)^k)Z^{\ast}_{\varphi}(w)\] holds.
    \end{enumerate}
\end{lemma}
\begin{proof}
    One can show it by induction using the famous equality
    \begin{equation}
        \exp_{\ast}\left(-\sum_{k=1}^{\infty}\frac{y^k}{k}t^k\right) = \sum_{m=0}^{\infty}(-1)^{m}(y^1)^{m}t^{m},
    \end{equation}
    where $\exp_{\ast}(t)$ denotes the exponential function in the algebra $(\fH^{1},\ast)\jump{t}$.
    This formula is, for example, shown in \cite[Remark 3.2]{hms}.
\end{proof}

\subsection{$S_{3}$-action}\label{sec:S_3}
Hereafter, $\mu\in\bk$ is fixed.\\

We define $\bch\in\hff$ to be the Baker--Campbell--Hausdorff series, namely
\[ \bch \coloneqq \log(\exp(e_0)\exp(e_1)) = e_{0}+e_1+\frac{1}{2}[e_0,e_1]+\cdots.\]
Moreover, the twisted version is defined as follows: the quantity $\bch(te_{0},te_{1})$, as an element of $\hcV_{\bk[t]}\coloneqq\bk[t]\langle\!\langle e_{0},e_{1}\rangle\!\rangle$, has the image $0$ under the algebra surjection $\hcV_{\bk[t]}\twoheadrightarrow\hcV$ given by $t\mapsto 0$ and $e_{i}\mapsto e_{i}$. Hence the quantity $\bch_{t}\coloneqq t^{-1}\bch(te_0,te_1)$ is well-defined in $\hcV_{\bk[t]}$. For each $\mu\in\bk$, we can define $\bch_{\mu}\in\hcV$ via the map induced from $\bk[t]\to\bk$; $t\mapsto\mu$. 
\begin{definition}[\cite{ef4}]\label{def:inertia}
    Let $\mu\in\bk$.
    \begin{enumerate}
        \item We say that $\varphi\in\cG_{\Quad}^{\mu}$ is \emph{inertia-preserving} if, there exists $\psi\in\Pi$ such that the equality \[\bch_{\mu}(\varphi e_{0}\varphi^{-1},\psi e_{\infty}\psi^{-1})=-e_{1}\] holds in $\hcV$.
        \item We denote by $\cG_{\inert}^{\mu}$ the set of all inertia-preserving element of $\hcV$.
    \end{enumerate}
\end{definition}
By \cite[Lemma 0.17 (a)]{ef4}, the element $\psi$ in Definition \ref{def:inertia}, so-called \emph{partner} of $\varphi$, 
is uniquely determined with the condition
$\log(\psi)\equiv\mu e_1/2\pmod{\fG}$.
We denote the partner of $\varphi$ by $h_\varphi$.
By \cite[Theorem 3.6 (2) and Corollary 5.14]{km26}, we have
\[
    \WDMR_\mu\subseteq\cG^\mu_{\inert}.
\]
\begin{lemma}[\cite{ef4}]
    \begin{enumerate}
        \item $(\cG^{0}_{\inert},\circledast)$ forms a group.
        \item For each $\mu\in\bk$, the pair $(\cG^0_{\inert},\cG^{\mu}_{\inert})$ forms a subtorsor of $(\cG^0_{\Quad},\cG^{\mu}_{\Quad})$.
    \end{enumerate}
\end{lemma}
\begin{definition}\label{def:three_involutions}
    We define the map $\Theta,\rT,\Delta\colon\cG_{\inert}^{\mu}\to\cG$ by the equations
    \begin{align}
        \Theta(\varphi) &= \exp(-\mu e_{1}/2)h_{\varphi}(e_{\infty},e_{1}),\\
        \rT(\varphi) &= \exp(\mu e_{1}/2)h_{\varphi}(e_{0},e_{\infty})^{-1}\exp(\mu e_{\infty})\varphi(e_{0},e_{\infty})\exp(\mu e_{0}/2),
    \end{align}
    and $\Delta(\varphi)\coloneqq\varphi(e_{1},e_{0})^{-1}$.
\end{definition}

\begin{lemma}[{\cite[\S 6]{km26}}]
    \begin{enumerate}
        \item Three maps appearing in Definition \ref{def:three_involutions} define involutions of the torsor $(\cG^0_{\inert},\cG^{\mu}_{\inert})$. In other words, $\Theta,\rT$ and $\Delta$ generate a subgroup of the automorphism group of that torsor.
        \item The subgroup obtained in (1) is isomorphic to the symmetric group $S_{3}$.
    \end{enumerate}
\end{lemma}
Moreover, the following was shown by Ren \cite{ren26}:
\begin{theorem}
    For $\varphi\in\cG_{\inert}^{\mu}$, the following are equivalent:
    \begin{enumerate}
        \item $S^{\cW}(\varphi^{\ast}) = (\varphi^{\ast})^{-1}$.
        \item $\Theta(\varphi)=\varphi$.
    \end{enumerate} 
\end{theorem}
Since $\varphi^\ast$ is group-like for $\varphi\in\DMR_\mu$ and
$\DMR_\mu\subseteq\WDMR_\mu\subseteq\cG^\mu_{\inert}$, it follows that
$\Theta$ fixes $\DMR_\mu$ pointwise. On the other hand, it is a famous open problem whether $\Delta$ is identical on $\DMR_{\mu}$.
Kaneko and Yamamoto \cite[Theorem~6.7]{ky18} showed that the regularized double shuffle relations together with duality, expressed here by $\Delta(\varphi)=\varphi$, imply the Kawashima relations.

\section{Kawashima relations}\label{sec:2}
\subsection{Definition of the Kawashima structure}
\begin{definition}[Kawashima function]\label{def:kaw-function}
    Let $\varphi\in\cG$.
    We define the \emph{Kawashima function} to be a power series $F_{\varphi}(w;t)\in\bk\jump{t}$ associated with each $w\in\fH^1$: it is $\bbQ$-linearly given as by $1\mapsto 1$ and
    \[ F_{\varphi}(w;t) = \sum_{\substack{m\ge 1\\ n\ge 0}}(-1)^{r+n}Z_{\varphi}^{\ast}( (y^1)^{n} \ast y^1(y^1+e^0)^{k_1-1}e^0\cdots (y^1+e^0)^{k_r-1}e^0(y^1+e^0)^{m-1} )t^{m+n},\]
    for each $w=y^{k_1}\cdots y^{k_r}\in\fH^1$.
\end{definition}
\begin{remark}
    There are some differences between Kawashima's original definition and ours. One can check that they are essentially equivalent by applying \cite[Proof of Lemma 18]{hms_ohno}. Note that, for the series
    \[ \Phi_{\KZ} = 1+\sum_{r\ge 1}\sum_{\substack{k_1,\ldots,k_{r-1}\ge 1\\ k_r\ge 2}}\zeta(k_1,\ldots,k_r)y_{k_r}\cdots y_{k_1}+\cdots\in\cG^{2\pi i}_{\Quad}(\bbC),\]
    we have $F_{\Phi_{\KZ}}(y^{k_1}\cdots y^{k_r};t) = (-1)^{r}F_{(k_1,\ldots,k_r)}(z)$, where the right-hand side is written in Kawashima's notation \cite[\S 5]{kawashima}.
\end{remark}
When we define $\hcW_{\bk\jump{t}}$ by replacing $\bk$ by $\bk\jump{t}$, it is naturally isomorphic to $\hcW\jump{t}$ as a $\bk\jump{t}$-algebra. Hence we equip $\hcW\jump{t}$ with the completed Hopf $\bk\jump{t}$-algebra structure, especially the harmonic coproduct $\Delta^{\cW}$, which is $\bk\jump{t}$-linear. However we should again note that the coproducts, $\Delta^{\cW}$ and $\Delta^{\cV}$ on $\hcW\jump{t}$ and $\hcV$ respectively, are not compatible with the isomorphism $\shift_t\colon\hcV\to\hcW\jump{t}$ of $\bk\jump{t}$-modules. 

\begin{definition}[Kawashima structure]
    We define a set $\Kaw_{\mu}$ to be the collection of every $\varphi\in\cG_{\Quad}^{\mu}$ such that the series
    \[ K_{\varphi}\coloneqq 1+\sum_{r\ge 1}\sum_{k_1,\ldots,k_r\ge 1}F_{\varphi}(y^{k_1}\cdots y^{k_r};t)y_{k_{r}}\cdots y_{k_{1}}\]
    is group-like in the completed Hopf algebra $\hcW\jump{t}$.
\end{definition}

\begin{remark}
    As mentioned in \S\ref{sec:S_3}, Kaneko--Yamamoto \cite{ky18} gave a proof of the inclusion $\DMR_{\mu}^{\Delta}\subseteq \Kaw_{\mu}$.
\end{remark}

\subsection{Kawashima relations and weak double shuffle relations}

\begin{lemma}\label{lem:kawashima_implies_wdmr}
    We have $\Kaw_{\mu}\subseteq\WDMR_{\mu}$ for all $\mu\in\bk$.
\end{lemma}
\begin{proof}
    Let $\varphi\in\Kaw_\mu$. Since $K_\varphi$ is group-like,
    Lemma \ref{lem:harmonic_dual} over $\bk\jump{t}$ shows that
    $F_\varphi(-;t)$ is multiplicative for $\ast$. Write
    $E_s=(1-sy^1)^{-1}$, with the inverse taken for concatenation.
    By Lemma \ref{lem:E_s}, it suffices to show that
    \[
        Z_\varphi^\ast(E_s\ast w)=Z_\varphi^\ast(E_s)Z_\varphi^\ast(w)
        \qquad(w\in\fH^1).
    \]

    We first record how the correction factor in $\varphi^\ast$ enters
    the calculation. For $v\in\fH^0$ we have
    \[
        \Gamma_\varphi(t)Z_\varphi^\ast(vE_t)
        =\bigl\langle\varphi\mid
        \rev^{\cV}\bigl((vE_t)(e_0,e_1)\bigr)\bigr\rangle,
    \]
    where $e^i$ is replaced by $e_i$ on the right. Indeed, the factor
    $\Gamma_\varphi(-e_1)^{-1}$ in $\varphi^\ast$ contributes only to
    the final copies of $y^1$ in $vE_t$. In particular,
    $Z_\varphi^\ast(E_t)=\Gamma_\varphi(t)^{-1}$. Since $\varphi\in\cG$,
    the coefficient functional on the right is a shuffle character
    taking $E_s$ to $1$. Since every nonempty word in $v$ ends in
    $e^0$, the trailing copies of $y^1$ in the shuffle product
    $E_s\sh(vE_t)$ give the factor $E_s\sh E_t=E_{s+t}$. Thus
    $E_s\sh(vE_t)\in\fH^0\jump{s,t}E_{s+t}$ and
    \begin{equation}\label{eq:kaw-shuffle}
        \Gamma_\varphi(s+t)Z_\varphi^\ast\bigl(E_s\sh(vE_t)\bigr)
        =\Gamma_\varphi(t)Z_\varphi^\ast(vE_t).
    \end{equation}

    For $w\in\fH^1$, collect the words in Definition \ref{def:kaw-function}
    into the series
    \[
        W_t(w)=\langle w\mid1\rangle+
        t y^1\left.w\right|_{y^k\mapsto -(e^0+y^1)^{k-1}e^0}
        \bigl(1-t(e^0+y^1)\bigr)^{-1},
    \]
    where $\langle w\mid1\rangle$ denotes the constant term of $w$.
    Reversing the order of letters and taking $x=e^0$ and $y=y^1$
    in the word identity of Ihara--Kaneko--Zagier
    \cite[(4.16) and (4.18)]{ikz06}, we obtain
    \[
        E_s\ast u=E_s\sh
        \left.u\right|_{\substack{e^0\mapsto(1+s y^1)^{-1}e^0\\
                                 e^0+y^1\mapsto e^0+y^1}}
        \qquad(u\in\fH^1).
    \]
    At $s=-t$ this substitution sends $W_t(1)$ to $E_t$, so that
    $E_{-t}\ast W_t(1)=1$. Hence, including the empty word, we have
    \[
        F_\varphi(w;t)=Z_\varphi^\ast\bigl(E_{-t}\ast W_t(w)\bigr).
    \]
    We claim that
    \[
        E_s\ast W_t(E_s\ast w)=E_s\sh W_t(w).
    \]
    Indeed, the recursion for $\ast$ gives
    \[
        E_s\ast(y^{k_1}\cdots y^{k_r})
        =E_s(y^{k_1}+s y^{k_1+1})E_s\cdots(y^{k_r}+s y^{k_r+1})E_s.
    \]
    Applying the substitution defining $W_t$ to the initial $E_s$ and
    to each subsequent block gives
    \begin{align*}
        E_s&\longmapsto (1+s e^0)^{-1},\\
        (y^k+s y^{k+1})E_s&\longmapsto
        -(e^0+y^1)^{k-1}
        \bigl(1+s(e^0+y^1)\bigr)e^0(1+s e^0)^{-1}.
    \end{align*}
    Thus $W_t(E_s\ast w)$ is obtained from $W_t(w)$ by fixing $e^0+y^1$
    and sending $y^1$ to $y^1(1+s e^0)^{-1}$.
    This is the inverse of the substitution in the word identity,
    proving the claim.

    Over $\bbQ\jump{t}$ the image of $W_t$ is
    \[
        W_t(\fH^1\jump{t})=
        \bigl(\bbQ\jump{t}+t y^1\fH\jump{t}e^0\bigr)E_t.
    \]
    Indeed, the substituted nonempty words span $\fH e^0$, since
    $e^0+y^1$ and $e^0$ freely generate $\fH$. On multiplying $W_t(w)$
    on the right by $1-t y^1$, the last factor becomes
    \[
        \bigl(1-t(e^0+y^1)\bigr)^{-1}(1-t y^1)
        =1+t\bigl(1-t(e^0+y^1)\bigr)^{-1}e^0,
    \]
    and both this factor and its inverse belong to $1+t\fH\jump{t}e^0$.
    Also $W_t(1)(1-t y^1)\in 1+t y^1\fH\jump{t}e^0$.

    The claim and \eqref{eq:kaw-shuffle} now give
    \begin{align*}
        \Gamma_\varphi(s+t)Z_\varphi^\ast\bigl(E_s\ast W_t(E_s\ast w)\bigr)
        &=\Gamma_\varphi(t)Z_\varphi^\ast(W_t(w))\\
        &=F_\varphi(E_{-t};t)F_\varphi(w;t),
    \end{align*}
    where the second equality follows by setting $s=-t$ in the first
    and using the multiplicativity of $F_\varphi$. Multiplying through
    by $F_\varphi(E_s;t)$ changes the last expression to
    \[
        F_\varphi(E_{-t};t)F_\varphi(E_s\ast w;t)
        =\Gamma_\varphi(t)Z_\varphi^\ast(W_t(E_s\ast w)).
    \]
    Since $E_s\equiv1\pmod{s}$, it is invertible for $\ast$.
    By the description of the image of $W_t$, for each $v\in\fH^0$
    we may therefore choose $w\in\fH^1\jump{s,t}$ such that
    $W_t(E_s\ast w)=t vE_t$. Cancelling $t$ gives
    \begin{equation}\label{eq:kaw-regularization}
        \Gamma_\varphi(s+t)F_\varphi(E_s;t)
        Z_\varphi^\ast\bigl(E_s\ast(vE_t)\bigr)
        =\Gamma_\varphi(t)Z_\varphi^\ast(vE_t).
    \end{equation}

    For $v=1$ the right-hand side is $1$. Interchanging $s$ and $t$
    and using the commutativity of $\ast$ gives
    $F_\varphi(E_s;t)=F_\varphi(E_t;s)$. Comparing coefficients of $s$
    and applying Definition \ref{def:kaw-function} to $(y^1)^m$ yields
    \[
        F_\varphi(y^1;t)=\sum_{m\ge1}(-t)^m Z_\varphi^\ast(y^{m+1})
        =-\frac{\Gamma_\varphi'(t)}{\Gamma_\varphi(t)},
    \]
    since $Z_\varphi^\ast(y^{m+1})=-\langle\varphi\mid e_0^m e_1\rangle$
    for $m\ge1$.
    Hence the coefficient of $s$ in \eqref{eq:kaw-regularization} gives
    $Z_\varphi^\ast(y^1\ast(vE_t))=0$. Every word in $\fH^1$ is of the
    form $v(y^1)^n$ with $v\in\fH^0$, so
    $Z_\varphi^\ast(y^1\ast w)=0$ for all $w\in\fH^1$.

    Finally, setting $t=0$ in \eqref{eq:kaw-regularization} proves the
    desired identity on $\fH^0$. Both sides vanish on $y^1\ast\fH^1$ by
    associativity. These two subspaces span $\fH^1$, since for $n\ge1$
    the product $y^1\ast\bigl(v(y^1)^{n-1}\bigr)$ equals $n v(y^1)^n$
    plus terms with fewer than $n$ final copies of $y^1$.
\end{proof}
Recall that $K_{\varphi}$ is the generating function 
\[K_{\varphi} = \sum_{r=0}^{\infty}\sum_{k_1,\ldots,k_r\ge 1}F_{\varphi}(y^{k_1}\cdots y^{k_r};t)y_{k_r}\cdots y_{k_1}\]
of the Kawashima functions.
\begin{lemma}\label{lem:gpt_11}
    Let $\varphi\in\WDMR_{\mu}$. Then we have
    \[\Gamma_{\varphi}(t)\Gamma_{\varphi}(-t)\rev^{\cW}(K_{\varphi}) = \shift_t\left(1+(\varphi^{-1})^{1}(e_{\infty},e_0)e_0\right).\]
\end{lemma}
\begin{proof}
    From the assumption and Lemma \ref{lem:E_s}, we have
    \begin{align}
        &F_{\varphi}(w;t)\\
        &=\sum_{\substack{m\ge 1\\ n\ge 0}}(-1)^{r+n}Z_{\varphi}^{\ast}( (y^1)^{n} ) Z_{\varphi}^{\ast} (y^1(y^1+e^0)^{k_1-1}e^0\cdots (y^1+e^0)^{k_r-1}e^0(y^1+e^0)^{m-1} )t^{m+n} \\
        &= \Gamma_{\varphi}(-t)^{-1}\sum_{m\ge 1}(-1)^{r}Z_{\varphi}^{\ast} (y^1(y^1+e^0)^{k_1-1}e^0\cdots (y^1+e^0)^{k_r-1}e^0(y^1+e^0)^{m-1} )t^{m},
    \end{align}
    for every $w=y^{k_1}\cdots y^{k_r}\in\fH^1$.
    Hence we obtain
    \begin{align}
        &\rev^{\cW}(K_{\varphi})\\
        &= \begin{multlined}[t]1+\sum_{r\ge 1}\sum_{k_1,\ldots,k_r\ge 1}\Gamma_{\varphi}(-t)^{-1}\\
            \cdot\sum_{m\ge 1}(-1)^{r}Z_{\varphi}^{\ast} (y^1(y^1+e^0)^{k_1-1}e^0\cdots (y^1+e^0)^{k_r-1}e^0(y^1+e^0)^{m-1} )t^{m}y_{k_{1}}\cdots y_{k_{r}}\end{multlined}\\
        &= \Gamma_\varphi(-t)^{-1}\shift_t(1+Qe_0),
    \end{align}
    where $Q\coloneqq(S^{\cV}(\varphi^\ast))^1(e_\infty,e_0)$.
    The last equality is shown as follows: the algebra anti-automorphism $f\mapsto S^{\cV}(f)(e_\infty,e_0)$ of $\hcV$ sends
    $y_k$ to $e_0(e_0+e_1)^{k-1}$. Thus, by the definition of $Z_\varphi^\ast$, one has
    \[
        1+e_0Q=S^{\cV}(\varphi^\ast)(e_\infty,e_0)
        =1+\sum_u Z_\varphi^\ast(y^1u)e_0\cdot u(e_0+e_1,e_0),
    \]
    where $u$ runs over every (possibly empty) word in $e^0$ and $y^1$, and $u(e_0+e_1,e_0)$ denotes the image of $u$ under the algebra homomorphism $\fH^1\to\cV$ sending $e^0$ to $e_0+e_1$ and $y^1$ to $e_0$.
    Since $e_0$ can arise from either letter and $e_1$ only from $y^1$,
    for every word $v$ in $e_0,e_1$ we have
    \[
        \langle Q\mid v\rangle=Z_\varphi^\ast\bigl(y^1v(e^0+y^1,e^0)\bigr).
    \]

    To compute the coefficient of the empty word, put
    \[
        A=(1+y^1t)^{-1},\qquad
        B=1+\sum_{m\ge1}y^1(e^0+y^1)^{m-1}t^m
        =\left(1-\sum_{k\ge1}y^kt^k\right)^{-1},
    \]
    where the inverses are taken with respect to concatenation.
    Taking $v=e_0^{m-1}$ above, we see that the coefficient of $1$ in
    $\shift_t(1+Qe_0)$ is $Z_\varphi^\ast(B)$. The recursion for $\ast$ gives
    \[
        A\ast B=1+(A\ast B)\left(-y^1t+\sum_{k\ge1}y^kt^k
        -\sum_{k\ge1}y^{k+1}t^{k+1}\right)=1.
    \]
    Since $\varphi(0,t)=1$, we have
    $Z_\varphi^\ast(A)=\varphi^\ast(0,t)=\Gamma_\varphi(-t)^{-1}$.
    Thus Lemma \ref{lem:E_s} gives
    \[
        \Gamma_\varphi(-t)^{-1}Z_\varphi^\ast(B)
        =Z_\varphi^\ast(A)Z_\varphi^\ast(B)=Z_\varphi^\ast(A\ast B)=1.
    \]
    Finally, since $S^{\cV}(\varphi)=\varphi^{-1}$, we have
    \[
        (1+e_0Q)\Gamma_\varphi(e_0)
        =S^{\cV}(1+\varphi_1e_1)(e_\infty,e_0)
        =1+e_0(\varphi^{-1})^1(e_\infty,e_0).
    \]
    Multiplying on the right by $e_0$, cancelling the initial $e_0$
    and using $\shift_t(fe_0^j)=t^j\shift_t(f)$, we obtain
    \begin{align}
        \shift_t\bigl(1+(\varphi^{-1})^1(e_\infty,e_0)e_0\bigr)
        &=\Gamma_\varphi(t)\shift_t(1+Qe_0)\\
        &=\Gamma_\varphi(t)\Gamma_\varphi(-t)\rev^{\cW}(K_\varphi).
    \end{align}
\end{proof}

\section{Double shuffle structure and $S_{3}$-action}\label{sec:3}
\subsection{Recovering $\Theta$ from $\rT$}
We use the power series
\[\re_\mu(t)=\sum_{n\ge 0}\frac{(\mu t)^n}{(n+1)!}=\frac{\exp(\mu t)-1}{\mu t}\in\bk\jump{t}.\]
It is available even if $\mu$ is a zero divisor or zero.
\begin{lemma}\label{lem:inert_lemma}
    Let $\varphi\in\cG_{\inert}^{\mu}$ and put $\tau\coloneqq\rT(\varphi)$ and $\theta\coloneqq\Theta(\varphi)$. Then we have
    \begin{equation}\label{eq:inert_lemma}
    1+(\tau^{-1})^{1}(e_{\infty},e_0)e_0 = (1+\theta_{1}e_1)^{-1}\theta\cdot \frac{\mu e_0}{\exp(\mu e_0/2)-\exp(-\mu e_0/2)}.
    \end{equation}
\end{lemma}
\begin{proof}
    Let $h=h_\theta$ be the partner of $\theta$ and put $q=\tau^{-1}(e_\infty,e_0)$ (only in this proof). 
    Since $\Theta$ is an involution, we have $h=\exp(\mu e_1/2)\varphi(e_\infty,e_1)$.
    Substitution in the definition of $\rT$ gives
    \[
       q=\exp(-\mu e_\infty/2)h^{-1}\theta\exp(-\mu e_0/2),
    \]
    while the defining equation of $\theta\in\cG^{\mu}_{\inert}$ yields
    $-he_\infty h^{-1}=\bch_\mu(e_1,\theta e_0\theta^{-1})$.
    Consequently one has
    \begin{equation}\label{eq:partner-difference}
     \frac{\exp(-\mu e_\infty/2)q\exp(-\mu e_0/2)
            -\exp(\mu e_\infty/2)q\exp(\mu e_0/2)}{\mu}
       =h^{-1}e_1 \re_\mu(e_1)\theta.
    \end{equation}
    We also consider the linear map $d\colon \hcV\to\hcV$; $f\mapsto f^0-f^1$. The equalities
    $d(uv)=d(u)v+\langle u\mid1\rangle d(v)$ ($u,v\in\hcV$) and $d(q)=(\tau^{-1})^1(e_\infty,e_0)$ are easily checked.
    Applying $-d$ to \eqref{eq:partner-difference}, we have
    \[
       (1+d(q)e_0)s_\mu(e_0)
        =\bigl(1-d(h^{-1})e_1\bigr)\re_\mu(e_1)\theta .
    \]
    Comparing the projections of both sides on $\hcW$, we obtain
    \[ 1 = (1-d(h^{-1})e_1)\re_{\mu}(e_1)\cdot (1+\theta_1e_1), \]
    and therefore \eqref{eq:inert_lemma}.
\end{proof}
For later use, in the same setting as the above proof, let us show
    \begin{equation}\label{eq:cross-antipode}
       S^{\cW}(1+\varphi_1e_1)\cdot\exp(-\mu e_1/2)\re_{\mu}(e_1)\cdot (1+\theta_1e_1)=1 .
    \end{equation}
Indeed, by the product rule for $d$, one has
    \begin{align}
      \bigl(1-d(h^{-1})e_1\bigr)\exp(\mu e_1/2)
        &=1-S^{\cV}(\varphi_1)(e_\infty,e_1)e_1\\
        &=S^{\cW}(1+\varphi_1e_1).
    \end{align}
\subsection{Double shuffle structure under $\rT$}
\begin{lemma}\label{lem:dmr_skaw}
    Let $\varphi\in\cG_{\Quad}^{\mu}$. Then the following are equivalent.
    \begin{enumerate}
        \item $\varphi\in\cG_{\inert}^\mu$ and $\rT(\varphi)\in\DMR_\mu$.
        \item There exists $\theta\in\DMR_{\mu}$ such that \eqref{eq:inert_lemma} holds for $\tau\coloneqq\varphi$. 
    \end{enumerate}
    Moreover, if one of these conditions is satisfied, then the element $\theta$ in (2) is equal to $\rT(\varphi)$.
\end{lemma}
\begin{proof}
    Assume (1) and put $\theta=\rT(\varphi)$. Then one has $\Theta(\theta)=\theta$
    and $\rT(\theta)=\varphi$, thus Lemma \ref{lem:inert_lemma} applied to
    $\theta$ gives (2).

    Conversely, let $\theta$ be as in (2). Applying the same lemma to
    $\theta$ and comparing the two left-hand sides of
    \eqref{eq:inert_lemma}, we obtain
    \[
       (\varphi^{-1})^1=(\rT(\theta)^{-1})^1.
    \]
    Since each element $f\in\Pi$ is uniquely determined from $f^1$ (cf.~the so-called \emph{shuffle regularization} \cite[Theorem 1.170]{bgf}), we have $\varphi=\rT(\theta)$.
\end{proof}

\begin{lemma}\label{lem:kaw_theta}
    All elements of $\rT(\Kaw_{\mu})$ is $\Theta$-invariant. In other words, for all $g\in\rT(\Kaw_{\mu})$, the element $h_g$ is equal to $\exp(\mu e_1/2)s_{0,\infty}(g)$, where $s_{0,\infty}$ is the automorphism of $\hcV$ determined by $e_{0}\mapsto e_{\infty}$ and $e_{1}\mapsto e_1$.
\end{lemma}
\begin{proof}
    It is shown from the equality $\rT\Theta\rT=\Delta$ and the fact that every element of $\Kaw_{\mu}$ is $\Delta$-invariant \cite[Corollary 7.2]{kawashima}.
\end{proof}

\subsection{From $\DMR$ to $\Kaw$}
In this section, we show the equality
\begin{equation}\label{eq:easy}
 \rT(\DMR_{\mu}) \subseteq \Kaw_{\mu}.
\end{equation}

\begin{lemma}\label{lem:12}
    Let $g\in\DMR_{\mu}$. Then the element $(g^{\ast})^{-1}\cdot \exp(-t\partial_0)(g^{\ast})$ is group-like in $\hcW\jump{t}$.
\end{lemma}
\begin{proof}
    We have $\partial_0y_1=0$ and $\partial_0y_k=(k-1)y_{k-1}$
    for $k\geq2$. Applying $\partial_0\otimes\id+\id\otimes\partial_0$
    to $\Delta^{\cW}(y_k)$ gives $(k-1)\Delta^{\cW}(y_{k-1})$ for $k\geq2$, since
    the coefficient of $y_i\otimes y_j$ with $i+j=k-1$ is $i+j$. By the Leibniz rule, this proves that $\partial_0$ is a Hopf derivation of $\hcW$, namely
    \[
       \Delta^{\cW}\partial_0
       =(\partial_0\otimes\id+\id\otimes\partial_0)\Delta^{\cW}.
    \]
    It shows that
    $\exp(-t\partial_0)(g^\ast)$ is group-like.
\end{proof}

\begin{lemma}\label{lem:reflection}
    Let $g\in\DMR_{\mu}$. Then we have
    \[\frac{\mu t}{\exp(\mu t/2)-\exp(-\mu t/2)} = \Gamma_{g}(t)\Gamma_{g}(-t).\]
\end{lemma}
\begin{proof}
    This equality is shown in \cite[Theorem 4.5]{li10} to be equivalent to the formula
    \[ Z_{g}^{\ast}(y^{2k}) = -\frac{\mu^{2k}}{2(2k!)}B_{2k} \]
    for all $k\ge 1$. It holds unconditionally for $g\in\DMR_{\mu}$ by \cite[Proposition 5.20]{agzt}. 
\end{proof}

\begin{lemma}
    The inclusion \eqref{eq:easy} is true.
\end{lemma}
\begin{proof}
    Let $\theta\in\DMR_\mu$ and put $\varphi=\rT(\theta)$.
    Since the set $\WDMR_\mu$ is stable under the action of $\rT=\Delta\Theta\Delta$, as shown in \cite{km26} and \cite{at12}, we have $\varphi\in\WDMR_\mu$. From \ref{lem:dmr_skaw}, the equality
    \[
       1+(\varphi^{-1})^1(e_\infty,e_0)e_0
       =(1+\theta_1e_1)^{-1}\theta\cdot \frac{\mu e_0}{\exp(\mu e_0/2)-\exp(-\mu e_0/2)}
    \]
    holds, and therefore 
    \[ \Gamma_{\varphi}(t)\Gamma_{\varphi}(-t)\rev^{\cW}(K_{\varphi}) = \shift_{t}\left((1+\theta_1e_1)^{-1}\theta\cdot \frac{\mu e_0}{\exp(\mu e_0/2)-\exp(-\mu e_0/2)}\right). \]
    Applying Lemma \ref{lem:derivation} here, we have
    \begin{align}
       &\Gamma_\varphi(t)\Gamma_\varphi(-t)\rev^{\cW}(K_\varphi)\\
       &=(1+\theta_1e_1)^{-1}\shift_t(\theta)\frac{\mu e_0}{\exp(\mu t/2)-\exp(-\mu t/2)}\\
        &=(1+\theta_1e_1)\exp(-t\partial_0)(1+\theta_1e_1)\frac{\mu t}{\exp(\mu t/2)-\exp(-\mu t/2)}\\
       &=(\theta^\ast)^{-1}
         \exp(-t\partial_0)(\theta^\ast)\frac{\mu t}{\exp(\mu t/2)-\exp(-\mu t/2)}.
    \end{align}
    Taking the constant terms and using Lemma \ref{lem:12}, we have
    \[\Gamma_\varphi(t)\Gamma_\varphi(-t)=\frac{\mu t}{\exp(\mu t/2)-\exp(-\mu t/2)}.\]
    Hence we obtain
    \[
        \rev^{\cW}(K_\varphi)
           =(\theta^\ast)^{-1}\exp(-t\partial_0)(\theta^\ast).
    \]
    Since $\rev^{\cW}$ is a coalgebra automorphism of $\hcW$, Lemma \ref{lem:12}
    gives $\varphi\in\Kaw_\mu$.
\end{proof}

\section{From Kawashima relations to double shuffle relations}\label{sec:4}
The rest part is to show
\begin{equation}\label{eq:hard}
    \rT(\DMR_{\mu}) \supseteq \Kaw_{\mu}.
\end{equation}
We shall use the so-called Deligne--Terasoma approach \cite{dt}, explicitly formulated in \cite{ef1}, \cite{ef2}, \cite{ef3} and \cite{ey}. The essential goal is the commutativity of the diagram in \cite[THeorem 11.13]{ef1}, where the associator condition is replaced by the $\rT$-image of Kawashima relations.\\

For a $\bk$-algebra $A$, denote by $M_{m\times n}(A)$ the module of $m\times n$-matrices.

\subsection{Preparation for the Deligne--Terasoma approach}
We use the notation $\hcV^{\otimes 2}$ for the completed tensor product $\hcV\hotimes\hcV$. We also use the localization $\hcV[1/e_1]$ and $\hcM[1/e_1] \coloneqq \hcV[1/e_1]/\hcV[1/e_1]e_0$. Following \cite{ef4}, the image of $1\in\hcV$ in $\hcM=\hcV/\hcV e_0$ is denoted by $1_{\cM}$.\\

By abuse of notation, denote $e_{i}\coloneqq e_{i}\otimes 1$ and $f_{i}\coloneqq 1\otimes e_i$ as elements in $\hcV^{\otimes 2}$, for $i\in\{0,1\}$. Put
\[ \col_{1} \coloneqq \begin{pmatrix}1 \\ -1 \\ 0\end{pmatrix}\quad\row_1 \coloneqq (e_1,-f_1,0) \]
and define the continuous algebra homomorphism $\rho\colon\hcV\to M_{3}(\hcV^{\otimes 2})$ by
\[\rho(e_0) \coloneqq \begin{pmatrix}
    e_0 & 0 & 0 \\ 0 & f_0-e_1 & -e_1 \\ 0 & e_0+e_1-f_0 & e_0+e_1
\end{pmatrix},\]
and $\rho(e_1)\coloneqq \col_1\row_1$. Note that it is the same objects defined in \cite[\S 5.2.3]{ef1}. Moreover, we put
\[\col_{0}\coloneqq\begin{pmatrix}
    0 \\ -e_1 \\ e_1
\end{pmatrix},\quad \col_{\infty} \coloneqq \begin{pmatrix}
    f_1 \\ 0 \\ -f_1
\end{pmatrix},\]
and consider the free $\hcV^{\otimes 2}$-submodule
\[ \cL \coloneqq \col_{0}\hcV^{\otimes 2} \oplus \col_{\infty}\hcV^{\otimes 2}\subset M_{3\times 1}(\hcV^{\otimes 2}).\]
\begin{lemma}\label{lem:stable-columns}
    The submodule $\cL\subset M_{3\times 1}(\hcV^{\otimes 2})$ is stable under the action $\rho$, namely $\rho(\varphi)(\cL)\subseteq\cL$ for all $\varphi\in\hcV$.
\end{lemma}
\begin{proof}
    Direct multiplication gives
    \begin{align*}
       \rho(e_0)\col_0&=\col_0 f_0,&
       \rho(e_0)\col_\infty&=-\col_0 f_1+\col_\infty e_0,\\
       \rho(e_1)\col_0&=\col_0 f_1+\col_\infty e_1,&
       \rho(e_1)\col_\infty&=\col_0 f_1+\col_\infty e_1 .
    \end{align*}
    Thus both generators preserve $\cL$. The assertion follows by
    multiplicativity and continuity, since $\cL$ is closed
    (its two coordinates are recovered from the first two entries).
\end{proof} 
\begin{remark}
    For $a\in\{0,1,\infty\}$, the column $\col_{a}$ is an eigenvector of $\rho(e_{a})$. In other words, the equalities
    \begin{align}
        \rho(e_0)\col_0 &= \col_0f_0,\\
        \rho(e_1)\col_1 &= \col_1(e_1+f_1)
    \end{align}
    and 
    \[\rho(e_{\infty})\col_{\infty} = \col_{\infty}e_{\infty} \coloneqq \col_{\infty}(-e_0-e_1)\]
    hold.
\end{remark}
We also use the coordinate projections:
\begin{align}
    \pr_{0}\colon \cL \to \hcV^{\otimes 2};&~\col_0a+\col_{\infty}b\mapsto a,\\
    \pr_{\infty}\colon \cL \to \hcV^{\otimes 2};&~\col_0a+\col_{\infty}b\mapsto b.
\end{align}
We regard them as right $\hcV^{\otimes 2}$-linear forms on $\cL$.

\subsection{Harmonic coproduct via matrices}
The anti-automorphism $\rev^{-\cW}$ of $\hcW$ sending
$y_k$ to $(-1)^k y_k$ preserves the coproduct $\Delta^{\cW}$.

\begin{lemma}\label{lem:intertwining}
    Let $w\in\hcW$. The row $(e_1f_1)^{-1}\row_1$ intertwines $\rho(w)$
    and $\Delta^{\cW}(w)$. The column $\col_1e_1f_1$ intertwines
    $\Delta^{\cW}(\rev^{-\cW}(w))$ and $\rho(S^{\cV}(w))$.
    In other words, the following diagrams commute.
    \begin{enumerate}
        \item \[\xymatrix{
            \cL \ar[rr]^-{\pr_0+\pr_{\infty}} \ar[d]_-{\rho(w)} &{}& \hcV^{\otimes 2} \ar[d]^-{\Delta^{\cW}(w)\cdot(\hyp)} \\
            \cL \ar[rr]_-{\pr_0+\pr_{\infty}} &{}& \hcV^{\otimes 2}
        }\]
        \item \[\xymatrix{
            \hcV^{\otimes 2} \ar[rr]^-{\col_{1}e_1f_1\cdot(\hyp)} \ar[d]_-{\Delta^{\cW}(\rev^{-\cW}(w))\cdot(\hyp)} &{}& \cL \ar[d]^-{\rho(S^{\cV}(w))} \\ 
            \hcV^{\otimes 2} \ar[rr]_-{\col_1e_1f_1} &{}& \cL
        }\]
    \end{enumerate}
\end{lemma}
\begin{proof}
    The first one follows from \cite[Proposition 6.3]{ef1}.
    The second diagram is shown from the first and the equality $S^{\cV}(w)e_1=e_1\rev^{-\cW}(w)$. 
\end{proof}

\subsection{Harmonic defects and matrices}
For $g\in\cG^\mu_{\inert}$ let $h=h_g\in\Pi$ be its partner as in
\S\ref{sec:S_3}. We put
\begin{align*}
    B_g&\coloneqq(1+g_1e_1)^{\otimes2}
         \bigl(\Delta^{\cW}(1+g_1e_1)\bigr)^{-1},\\
    B'_g&\coloneqq(1+(h_1-h_0)e_1)^{\otimes2}
         \bigl(\Delta^{\cW}(1+(h_1-h_0)e_1)\bigr)^{-1}.
\end{align*}
Our goal is, as described in \S\ref{sec:beta}, to show that $B_g$ is a beta function.
We also introduce the decomposition
\[ \varphi = \sum_{m=0}^{\infty} \varphi_{[-\infty;m]}(-e_{\infty})^{m} \]
for each $\varphi\in\hcV$. It is uniquely characterized by requiring $\varphi_{[-\infty;m]}\in\hcW$. Note that the quantity $1+(h_1-h_0)e_1$ used to define $B'_g$ is equal to the constant term $h_{[-\infty;0]}$ with respect to the isomorphism 
\[ \hcV\to\hcW\jump{t};~h=\sum_{m=0}^{\infty}h_{[-\infty;m]}(-e_{\infty})^{m} \mapsto \sum_{m=0}^{\infty}h_{[-\infty;m]}t^{m}.\]

For the next two lemmas we write $r=\col_1e_1f_1=\col_0 f_1+\col_\infty e_1$.
We normalize the two columns in $\cL$ and the two right
$\hcV^{\otimes 2}$-linear forms on $\cL$ by putting
\begin{align*}
    n_0&=\rho(g)\col_0
       \left(\sum_{m\geq0}g_{[0;m]}\otimes ge_0^m\right)^{-1},\\
    n_\infty&=\rho(h)\col_\infty
       \left(\sum_{m\geq0}h\,(-e_\infty)^m\otimes h_{[-\infty;m]}\right)^{-1},\\
    \omega_0&=\left(\sum_{m\geq0}g_{[0;m]}\otimes h\,(-e_\infty)^m\right)
                          \pr_0\rho(h^{-1}),\\
    \omega_\infty&=\left(\sum_{m\geq0}ge_0^m\otimes h_{[-\infty;m]}\right)
                          \pr_\infty\rho(g^{-1}).
\end{align*}
All four sums have constant term $1$. Here $h\,(-e_\infty)^m$ denotes
the product of $h$ with the $m$-th power of $-e_\infty$.

\begin{lemma}\label{lem:col}
    Let $\varphi\in\Kaw_\mu$ and put $g=\rT(\varphi)$. Then
    \begin{align*}
       (\pr_0+\pr_\infty)n_0&=B_g^{-1},&
       (\pr_0+\pr_\infty)n_\infty&=(B'_g)^{-1},\\
       \omega_0 r Q_\mu(e_1+f_1)&=f_1 Q_\mu(f_1) B_g,&
       \omega_\infty r Q_{-\mu}(e_1+f_1)&=e_1 Q_{-\mu}(e_1) B'_g .
    \end{align*}
\end{lemma}
\begin{proof}
    By Lemma \ref{lem:kawashima_implies_wdmr} and
    \cite[Theorem 3.6(2) and Corollary 5.14]{km26},
    $\varphi\in\cG^\mu_{\inert}$. Thus $g$ is defined.
    By Lemma \ref{lem:kaw_theta}, $\Theta(g)=g$ and
    $h=\exp(\mu e_1/2)s_{0,\infty}(g)$. Put
    \[
       G(t)=\shift_t(g),\qquad
       Z(t)=\sum_{m\geq0}h_{[-\infty;m]}t^m
            =\exp(\mu e_1/2)s_{0,\infty}(G(-t)).
    \]
    In particular $G(0)=1+g_1e_1$ and $Z(0)=1+(h_1-h_0)e_1$.
    Apply $\shift_t$ to \eqref{eq:inert_lemma} with $g$ in place of
    $\varphi$, so that $\tau=\varphi$ and $\theta=g$.
    By Lemma \ref{lem:gpt_11} this gives
    \[
       \Gamma_\varphi(t)\Gamma_\varphi(-t)\rev^{\cW}(K_\varphi)
          =G(0)^{-1}G(t)s_\mu(t)^{-1}.
    \]
    The constant word coefficient of $G(t)$ is $1$, since
    $g(e_0,0)=1$. Comparing constant words and cancelling the resulting
    scalar unit, we see that $G(0)^{-1}G(t)=\rev^{\cW}(K_\varphi)$
    is group-like. Moreover $s_{0,\infty}$ preserves the harmonic
    coproduct: it sends the group-like series
    \[
        1+\sum_{k\geq1}y_k t^k=(1-te_0)^{-1}(1+te_\infty)
    \]
    to its inverse with $t$ replaced by $-t$. Thus $Z(0)^{-1}Z(t)$
    is also group-like. Equivalently, with $t$ common to both factors,
    \begin{equation}\label{eq:two-defects}
      \begin{aligned}
        B_g\Delta^{\cW}G(t)&=G(t)\otimes G(t),\\
        B'_g\Delta^{\cW}Z(t)&=Z(t)\otimes Z(t).
      \end{aligned}
    \end{equation}

    \smallskip\noindent\emph{The columns.}
    By Lemma \ref{lem:intertwining} and $\rho(e_0)\col_0=\col_0f_0$,
    \begin{align*}
      B_g(\pr_0+\pr_\infty)\rho(g)\col_0
        &=\sum_{m\geq0} B_g\Delta^{\cW}(g_{[0;m]})f_0^m\\
        &=\sum_{i,j\geq0}(g_{[0;i]}\otimes g_{[0;j]})f_0^{i+j}\\
        &=\sum_{i\geq0}g_{[0;i]}\otimes ge_0^i .
    \end{align*}
    The second step uses the first equality in \eqref{eq:two-defects},
    multiplying each coefficient on the right by $f_0^m$.
    Equivalently we applied $\id\hotimes_{\bk\jump{t}}\shift_t^{-1}$.
    Using $\rho(-e_\infty)\col_\infty=\col_\infty(-e_\infty)$ and
    the second equality gives
    \[
       B'_g(\pr_0+\pr_\infty)\rho(h)\col_\infty
          =\sum_{j\geq0}h(-e_\infty)^j\otimes h_{[-\infty;j]} .
    \]
    The two column identities follow by right multiplication.

    \smallskip\noindent\emph{The rows.}
    By \eqref{eq:cross-antipode} with $\Theta(g)=g$ we have
    $G(0)S^{\cW}(G(0))=s_\mu(e_1)^{-1}$. Group-likeness of
    $G(0)^{-1}G(t)$ therefore gives
    \[
       G(t)S^{\cW}(G(t))=s_\mu(e_1)^{-1}
          =Z(t)S^{\cW}(Z(t)).
    \]
    The second equality follows by the displayed formula for $Z(t)$.
    Since $\rev^{-\cW}s_{0,\infty}=S^{\cW}$ on $\hcW$, we obtain
    \begin{equation}\label{eq:two-inverses}
      \begin{aligned}
        G(t)^{-1}&=\rev^{-\cW}(Z(-t))Q_\mu(e_1),\\
        Z(t)^{-1}&=\rev^{-\cW}(G(-t))Q_{-\mu}(e_1).
      \end{aligned}
    \end{equation}
    For instance $\rev^{-\cW}(Z(-t))=S^{\cW}(G(t))\exp(-\mu e_1/2)$.

    For $\sum A_mt^m$ write $[\sum A_mt^m]_u=\sum u^m A_m$ in the
    following calculation. This is left evaluation and need not preserve
    products. Put $u=f_0+f_1$. Since
    $\pr_0\rho(-e_\infty)=u\pr_0$, $\pr_0 r=f_1$ and $h^{-1}=S^{\cV}(h)$,
    Lemma \ref{lem:intertwining} gives
    \[
        \pr_0\rho(h^{-1})r
           =\sum_{m\geq0}(-u)^m f_1
                    \Delta^{\cW}(\rev^{-\cW}(h_{[-\infty;m]})).
    \]
    Using \eqref{eq:two-inverses} and then inverting the first equality
    of \eqref{eq:two-defects}, we deduce
    \begin{align*}
     &\pr_0\rho(h^{-1})rQ_\mu(e_1+f_1)B_g^{-1}\\
     &\quad=[f_1\Delta^{\cW}(G(t)^{-1})B_g^{-1}]_u\\
     &\quad=[G(t)\otimes1]_u^{-1}\,[1\otimes e_1 G(t)^{-1}]_u\\
     &\quad=[G(t)\otimes1]_u^{-1}\,(1\otimes h^{-1})f_1 Q_\mu(f_1).
    \end{align*}
    In the second step $u$ and $f_1$ commute with the coefficients
    in the first factor, so $[G(t)^{-1}\otimes1]_u=[G(t)\otimes1]_u^{-1}$.
    For the last step use \eqref{eq:two-inverses},
    $e_1\rev^{-\cW}(w)=S^{\cV}(w)e_1$ and
    \[
         \sum_{m\geq0}e_\infty^m S^{\cV}(h_{[-\infty;m]})=h^{-1}.
    \]
    The left multiplier in $\omega_0$ is $(1\otimes h)[G(t)\otimes1]_u$,
    proving the first row identity. Likewise
    $\pr_\infty\rho(e_0)=e_0\pr_\infty$ and $\pr_\infty r=e_1$ give
    \begin{align*}
     &\pr_\infty\rho(g^{-1})rQ_{-\mu}(e_1+f_1)(B'_g)^{-1}\\
     &\quad=[e_1\Delta^{\cW}(Z(t)^{-1})(B'_g)^{-1}]_{e_0}\\
     &\quad=[1\otimes Z(t)]_{e_0}^{-1}
          [e_1 Z(t)^{-1}\otimes1]_{e_0}\\
     &\quad=[1\otimes Z(t)]_{e_0}^{-1}
            (g^{-1}\otimes1)e_1 Q_{-\mu}(e_1),
    \end{align*}
    where $\sum_m(-e_0)^m S^{\cV}(g_{[0;m]})=g^{-1}$.
    Multiplying on the left by $(g\otimes1)[1\otimes Z(t)]_{e_0}$
    proves the other row identity.
\end{proof}

\begin{lemma}\label{lem:kaw_42}
    Assume $\varphi\in\Kaw_{\mu}$ and put $g\coloneqq\rT(\varphi)$. Then we have
    \begin{equation}\label{eq:42}
       B_g^{-1} f_1 Q_\mu(f_1) B_g
        +(B'_g)^{-1} e_1 Q_{-\mu}(e_1) B'_g \exp(\mu(e_1+f_1))
        =(e_1+f_1) Q_\mu(e_1+f_1).
    \end{equation}
\end{lemma}
\begin{proof}
    Write $X=ge_0g^{-1}$, $Y=-he_\infty h^{-1}$
    and $P_\mu(v)=vQ_\mu(v)$. The partner identity is
    $Y=\bch_\mu(e_1,X)$. Equivalently $X=\bch_\mu(-e_1,Y)$, so we have
    \begin{equation}\label{eq:partner-pair}
       \begin{aligned}
         P_\mu(Y)&=P_\mu(X)+P_\mu(e_1)\exp(\mu X),\\
         P_\mu(X)&=P_\mu(Y)-P_{-\mu}(e_1)\exp(\mu Y).
       \end{aligned}
    \end{equation}
    By the matrices in the proof of Lemma~\ref{lem:stable-columns},
    \begin{align*}
       \rho(X)n_0&=n_0(1\otimes X),&
       \omega_0\rho(Y)&=(1\otimes Y)\omega_0,\\
       \rho(Y)n_\infty&=n_\infty(Y\otimes1),&
       \omega_\infty\rho(X)&=(X\otimes1)\omega_\infty .
    \end{align*}
    For instance $\rho(X)\rho(g)\col_0=\rho(g)\col_0 f_0$ and
    $\sum_m g_{[0;m]}\otimes ge_0^m$ is $1\otimes g$ times a series
    commuting with $f_0$. The other three equalities follow in the same way.

    We claim that $\omega_i n_j=\delta_{ij}$ for $i,j\in\{0,\infty\}$.
    The off-diagonal products vanish by $\pr_i\col_j=0$ for $i\ne j$.
    For the diagonal products, note that on $\cL$ we have
    \[
       \rho(P_{\pm\mu}(e_1))
            =r Q_{\pm\mu}(e_1+f_1)(\pr_0+\pr_\infty)
    \]
    since $\rho(e_1)=r(\pr_0+\pr_\infty)$ and
    $(\pr_0+\pr_\infty)r=e_1+f_1$. Apply $\rho$ to the first equality
    of \eqref{eq:partner-pair} and multiply by $\omega_0$ on the left
    and $n_0$ on the right. The middle product simplifies by
    Lemma \ref{lem:col} to
    \[
       \omega_0\rho(P_\mu(e_1))n_0=P_\mu(f_1)B_gB_g^{-1}=P_\mu(f_1).
    \]
    Subtracting the same equality in the second tensor factor gives
    \[
       (1\otimes P_\mu(Y))(\omega_0 n_0-1)
       =(\omega_0 n_0-1)(1\otimes P_\mu(X)).
    \]
    The second equality, with $\omega_\infty,n_\infty$, similarly gives
    \[
       (P_\mu(X)\otimes1)(\omega_\infty n_\infty-1)
         =(\omega_\infty n_\infty-1)(P_\mu(Y)\otimes1).
    \]
    A nonzero lowest homogeneous term $C$ of either difference would
    satisfy $(f_0+f_1)C=Cf_0$ or $e_0 C=C(e_0+e_1)$, respectively.
    In the first case use the free generators $f_0+f_1,f_0$ in the
    second factor. Every word of $C$ there must begin with $f_0+f_1$.
    Cancelling this initial letter and repeating gives $C=0$.
    The second case is identical in the first factor. This proves the claim.

    The coordinate matrix of $(n_0,n_\infty)$ has constant term the
    identity and is therefore invertible. Thus
    $\id_{\cL}=n_0\omega_0+n_\infty\omega_\infty$.
    Insert this identity between $\pr_0+\pr_\infty$ and $r$.
    Using Lemma \ref{lem:col} and
    $Q_\mu(v)=Q_{-\mu}(v)\exp(\mu v)$, we obtain
    \begin{align*}
       P_\mu(e_1+f_1)
       &=(\pr_0+\pr_\infty)(n_0\omega_0+n_\infty\omega_\infty)
          r Q_\mu(e_1+f_1)\\
       &=B_g^{-1}P_\mu(f_1)B_g+(B'_g)^{-1}P_{-\mu}(e_1)B'_g\exp(\mu(e_1+f_1)).
    \end{align*}
    The final exponential stays on the right of $B'_g$, as required.
\end{proof}

\subsection{Beta functions}\label{sec:beta}
\begin{lemma}\label{lem:42}
    For $g\in\cG^{\mu}_{\inert}$, the following are equivalent.
    \begin{enumerate}
        \item Both $B_g$ and $B'_g$ belong to $\bk\jump{e_1,f_1}$.
        \item The equality \eqref{eq:42} holds.
    \end{enumerate}
\end{lemma}
\begin{proof}
    The implication (1) $\implies$ (2) follows from
    \[
       f_1 Q_\mu(f_1)+e_1 Q_{-\mu}(e_1)\exp(\mu(e_1+f_1))
         =(e_1+f_1)Q_\mu(e_1+f_1).
    \]
    Conversely, let $\ab_0$ denote the specialization $e_0=f_0=0$.
    If one of $B_g-\ab_0(B_g)$ and $B'_g-\ab_0(B'_g)$ is nonzero,
    take the least degree $n$ occurring in either difference.
    Write $d,d'$ for their respective degree $n$ parts, one of which
    may be zero. Subtract the identity from \eqref{eq:42}
    and take degree $n+1$. For the first term the difference is
    \[
       B_g^{-1}[f_1Q_\mu(f_1),B_g-\ab_0(B_g)],
    \]
    whose degree $n+1$ part is $[f_1,d]$. The same calculation applies
    to the second term since the exponential has constant term $1$.
    We obtain
    \begin{equation}\label{eq:final1}
       [f_1,d]+[e_1,d']=0 .
    \end{equation}
    By cocommutativity both $d$ and $d'$ are fixed by interchange of
    the tensor factors, so
    \begin{equation}\label{eq:final2}
       [e_1,d]+[f_1,d']=0 .
    \end{equation}
    Adding and subtracting \eqref{eq:final1} and \eqref{eq:final2}
    gives $[f_1\pm e_1,d\pm d']=0$.

    The centralizer of $f_1\pm e_1$ is $\bk\jump{e_1,f_1}$.
    Indeed, in a homogeneous element of this centralizer the part
    containing $e_0$ still commutes with $f_1\pm e_1$.
    If nonzero, its terms of maximal first-factor degree must commute
    with $e_1$, by comparing the next first-factor degree.
    This is impossible since a homogeneous polynomial commuting with $e_1$
    is a multiple of a power of $e_1$, as one sees by successively
    cancelling the initial $e_1$. The same argument excludes $f_0$.
    Thus $d,d'\in\bk\jump{e_1,f_1}$, whereas $\ab_0(d)=\ab_0(d')=0$,
    a contradiction. No cancellation of $\mu$ is needed.
\end{proof}
\begin{lemma}\label{lem:beta}
    For $g\in\cG^{\mu}_{\inert}$, the following are equivalent.
    \begin{enumerate}
        \item One of the conditions in Lemma \ref{lem:42} is satisfied.
        \item $g\in\DMR_{\mu}$.
        \item \[B_g=\frac{\Gamma_{g}(-e_1)\Gamma_{g}(-f_1)}{\Gamma_g(-e_1-f_1)}.\]
    \end{enumerate}
\end{lemma}
\begin{proof}
    The equivalence (2) $\Longleftrightarrow$ (3) follows by expanding
    $\Delta^{\cW}(g^\ast)=g^\ast\otimes g^\ast$ and using the definition
    of $B_g$. Under (2), $\Theta(g)=g$, so $h=\exp(\mu e_1/2)s_{0,\infty}(g)$.
    As in Lemma \ref{lem:col}, this gives
    \[
       B'_g=\exp(\mu(e_1+f_1)/2)\,s_{0,\infty}^{\otimes2}(B_g)
                     \exp(-\mu(e_1+f_1)/2)=B_g,
    \]
    the last equality following from (3). Thus (1) holds.
    We show that (1) implies (3). Following \cite[Remark 1.1]{ef1}, we consider the free generators $\{u_{k}\}_{k\ge 1}$ of the completed algebra $\hcW$ defined by
    \[ \sum_{k=1}^{\infty}u_{k}t^{k} \coloneqq \log\left(1+\sum_{k=1}^{\infty}y_{k}t^{k}\right). \]
    These elements are primitive for the coproduct $\Delta^{\cW}$, and the abelianization $\hcW^{\ab}$ can be regarded as the commutative power series algebra $\bk\jump{u_1,u_2,\ldots}$. We denote by $f(\{c(u_{k})\}_{k\ge 1})$ the image of an element $f\in\hcW^{\ab}$ under an topological algebra $A$ and a continuous algebra homomorphism $c\colon\hcW^{\ab}\to A$.
    Put $F=\log((1+g_1e_1)^{\ab})$. In the abelianization the definition of $B_g$ gives
    \begin{equation}\label{eq:logB} \log(B_g) = F(\{u_{k}\otimes 1\}_{k\ge 1}) + F(\{1\otimes u_{k}\}_{k\ge 1}) - F(\{u_{k}\otimes 1+1\otimes u_k\}_{k\ge 1}). \end{equation}
    Since $\log(B_g)$ is independent of $u_j\otimes1,1\otimes u_j$ for each $j\ge 2$ (Lemma \ref{lem:42}), we can take the derivative $\partial/\partial (1\otimes u_j)$ on both sides as
    \[ 0 = (\partial_jF)( \{1\otimes u_k\}_{k\ge 1} ) - (\partial_jF)(\{u_{k}\otimes 1+1\otimes u_k\}_{k\ge 1}), \]
    where $\partial_jF$ denotes the element $\partial F/\partial u_j\in\bk\jump{u_1,u_2,\ldots}=\hcW^{\ab}$. Evaluating the image under the algebra surjection
    \[\hcW^{\ab}\hotimes\hcW^{\ab}\to \hcW^{\ab};~\begin{cases}
        u_k \otimes 1 \mapsto u_k,&{}\\
        1\otimes u_k \mapsto 0, &{}
    \end{cases}\]
    we obtain $\partial_jF\in\bk\subset\bk\jump{u_1,u_2,\ldots}$. From this fact, we have $F \in \bk\jump{e_1}\oplus\prod_{j\ge 2}\bk u_j$, and hence we can put it as
    \[ F = h(e_1) + \sum_{j\ge 2}c_ju_j\]
    by some $h\in\bk\jump{t}$ and $c_{j}\in\bk$ ($j\ge 2$). Since $u_j-y_j$ has always depth (the number of $y_k$'s) at least $2$, we have 
    \begin{align}
        c_j &= \langle F\mid u_j\rangle =\langle F\mid y_j\rangle\\
            &= \left\langle \left. (g_1e_1)^{\ab} - \frac{1}{2}((g_1e_1)^{\ab})^{2}+\cdots~\right|~y_j\right\rangle\\
        &= \langle (g_1e_1)^{\ab} \mid y_j\rangle \\
        &= -\langle g\mid e_0^{j-1}e_1\rangle
    \end{align}
    for each $j\ge 2$.
    Moreover, setting $e_0=0$ gives $g(0,e_1)=1$ and $u_j=-e_1^j/j$, so
    \[ 0 = h(e_1) - \sum_{j\ge2}c_j\frac{e_1^j}{j}
         = h(e_1) - \log(\Gamma_g(-e_1)).\]
    Therefore we have the desired result
    \[ \log(B_g) = \log(\Gamma_g(-e_1)) + \log(\Gamma_g(-f_1)) - \log(\Gamma_g(-e_1-f_1)), \]
    since abelianization is injective on $\bk\jump{e_1,f_1}$.
    Indeed, setting $y_k=0$ for $k>1$ in each factor gives a left inverse there.
\end{proof}
\begin{theorem}\label{thm:hard}
    The inclusion \eqref{eq:hard} is true.
\end{theorem}
\begin{proof}
    For $\varphi\in\Kaw_\mu$ we have $g=\rT(\varphi)\in\cG^\mu_{\inert}$.
    Lemmas \ref{lem:kaw_42}, \ref{lem:42} and \ref{lem:beta} give
    $g\in\DMR_\mu$, hence $\varphi=\rT(g)$.
\end{proof}

\section*{Use of AI}
The authors used ChatGPT 6.3 Astra to help improving the arguments in Lemma \ref{lem:gpt_11} and Section \ref{sec:4}.
The authors verified the contents of the paper and take full responsibility for the final manuscript.

\end{document}